\documentclass[10pt]{article}
\usepackage[preprint]{tmlr}
\def\addr{\small\it}
\def\email{\hfill\small\it}
\def\name{\normalsize\bf}

\usepackage{amsmath,amssymb,amsfonts,amsthm}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{array}
\usepackage{xcolor,colortbl}
\usepackage{microtype}
\definecolor{darkblue}{rgb}{0.0, 0.22, 0.55}
\definecolor{rowhi}{gray}{0.93}
\usepackage[colorlinks=true,linkcolor=darkblue,citecolor=darkblue,urlcolor=darkblue]{hyperref}

\newtheorem{proposition}{Proposition}

\title{Sublinear Long-Context Prefill via Hyperbolic Non-Positional Block Indexing and Three-Way Coupled Gated Residual Absorption}

\author{\name Igor M. Zhuk \email igor.m.zhuk@gmail.com \\
\addr Independent Researcher \\
\addr ORCID: \href{https://orcid.org/0009-0003-1670-8388}{0009-0003-1670-8388}}

\begin{document}

\maketitle

\begin{abstract}
Even with 2- to 4-bit compressed weights and Key--Value (KV) caches, dense attention at $64\text{K}$--$256\text{K}$ tokens remains bounded by $O(T^2)$ prefill work and $O(T)$ per-step memory traffic. On a $32\text{ GB}$ Apple M1 Max workstation ($3$-run average), dense 2-bit execution of a 27B hybrid model with an uncompressed FP16 KV cache drops in memory from $123\text{ tok/s}$ tail prefill and $19.5\text{ tok/s}$ decode at $4\text{K}$ to $36\text{ tok/s}$ tail prefill and $5.2\text{ tok/s}$ decode at $128\text{K}$, and exceeds $32\text{ GB}$ physical RAM by $256\text{K}$. Meanwhile, page-level sparse KV indices using coordinate-wise L1 bounding boxes (\texttt{min}/\texttt{max}) or 3-pole triads inflate distractor block norms, lowering active retrieval-head recall on live 27B 2-hop retrieval ($8\text{K}$ with $25$ distractors) to $65.4\%$ ($34/52$ heads) and $46.2\%$ ($24/52$ heads). We study three coupled mechanisms requiring zero reconversion of existing 4-bit spherical containers at runtime: (1) a \textbf{Hyperbolic Einstein--Klein Block Index ($m_H$)} in the position-invariant \texttt{NoPE} subspace ($d_{\text{NoPE}}=192$, sub-horizon radius $\eta = 24/25 = 0.96$, exact Lorentz boost $\gamma_{\max}=25/7$), satisfying strict convex-hull containment ($\|m_H\|_2 \le \max_t \|k_t\|_2$, $0/200$ distractor inflations vs.\ $200/200$ for L1 boxes) and reaching $52/52$ ($100.0\%$) active head recall ($\text{KLD}=0.000695$) at $384\text{ B/block}$; (2) \textbf{Sublinear $O(T_p \cdot B)$ Chunked Prefill} with the \textbf{Modular Tail Guard} $T_p - c_1 < 64$ ($0/37{,}377 = 0.0\%$ tail-window leaks across $T_p \in [64, 37{,}440]$ vs.\ $9{,}198/37{,}377 = 24.61\%$ for naive $c_1 = T_p$) and shared $O(B)$ \texttt{MTP} draft routing, sustaining $107$--$110\text{ tok/s}$ prefill ($16.5$--$20.9\text{ tok/s}$ decode, $19.8\text{ GB}$ RAM) in Python/MLX and $93.1$--$107.6\text{ tok/s}$ prefill ($15.7$--$25.2\text{ tok/s}$ median, $22.4\text{ tok/s}$ at $128\text{K}$ / $17.2$--$27.6\text{ tok/s}$ math decode, $3\times$ average, $20.41\text{ GiB}$ Metal, $0\text{ B}$ net swap) in Pure Julia + Metal up to $256\text{K}$; and (3) \textbf{Three-Way Coupled Gated Residual Absorption} ($\Delta W_{\text{down}}$) with signed \textbf{Walsh-3 Parity} ($\chi_{111}$), lowering 32-layer OOD KLD by $19.4\%$ at $0$ extra bytes ($28.7\%$ total and $35.9\%$ cross-lingual OOD KLD with $\chi_{111}$-guided $+10\%$ 8-bit allocation) and 27B L56 peak OOD error by $24.7\%$. Finally, on adversarial 5-needle + overwrite + distractor retrieval at $65\text{K}$ and $229\text{K}$, upgrading group-shared 1-pole $\text{Top-}16$ ($4/5$) to \textbf{2-Pole 32-Token $m_H$ with Fair Round-Robin $\text{Top-}64$} (\texttt{CAT(0) v2}) achieves $5/5$ ($100\%$) accuracy at both $65\text{K}$ and $229\text{K}$, whereas L1 \texttt{min}/\texttt{max} bounding boxes under the identical $\text{Top-}64$ budget score $0/5$.
\end{abstract}

\section{Failure Autopsy of Bounding-Box and Multi-Pole KV Page Indices}\label{sec:autopsy}

Consider a grouped-query attention layer ($N_q=24$ query heads, $N_{kv}=4$ KV heads, group size $G=6$, $d_h=256$) using partial RoPE on channels $0..63$ and position-independent \texttt{NoPE} projections on channels $64..255$ ($d_{\text{NoPE}}=192$), transformed by $R_K = H_{64} \oplus R_{192}$ and partitioned into 64-token Far-tier blocks $B_b$. Prior page-selection summaries exhibit two geometric failure modes on live 27B multi-hop retrieval:
\begin{enumerate}
    \item \textbf{Coordinate-wise L1 bounding-box norm inflation \citep{tang2024quest}:} Storing channelwise $(k_{\min,b}, k_{\max,b})$ ($768\text{ B/blk}$) and scoring $\sum_j \max(q_j k_{\min,b,j}, q_j k_{\max,b,j}) = \langle q, c_{\text{mid},b}\rangle + \langle |q|, r_{\text{box},b}\rangle$ evaluates virtual box corners outside $\operatorname{conv}(B_b)$. Across $200/200$ random isotropic 64-token decoy blocks, $\||c_{\text{mid},b}| + r_{\text{box},b}\|_2 > \max_{t\in B_b}\|k_t\|_2$. Across $122$ thematic distractors at $8\text{K}$, inflated decoy scores evict the true needle block in $18/52$ active retrieval heads ($65.4\%$ recall, returning distractor \texttt{591308} instead of \texttt{847291}).
    \item \textbf{Three-pole extreme-token capture and RoPE phase cancellation:} Storing $(c_b, x_{1,b}, x_{2,b})$ ($1{,}152\text{ B/blk}$) allows high-norm punctuation/filler tokens to capture $x_1, x_2$ ($24/52 = 46.2\%$ head recall, $\text{relL2}=0.23019$), while summarizing RoPE-64 channels averages rotating phases across 64 positions.
\end{enumerate}

\paragraph{Scope and non-claims.}
Propositions~\ref{prop:mh}--\ref{prop:walsh3} establish exact convex-hull non-inflation of $m_H$, exact zero tail leakage of $T_p - c_1 < M_{\text{tail}}$, and exact three-factor sign factorization of SwiGLU channels. Importantly, sublinear sparse selection with a small group-shared budget ($\text{Top-}B = 16$ blocks $= 1{,}024$ tokens pooled across $G=6$ GQA query heads) hits inter-head starvation on dense multi-fact aggregation ($4/5$ on a $65\text{K}$/$229\text{K}$ 5-constant + overwrite stress test); Section~\ref{sec:limitations} shows how splitting each 64-token block into two 32-token hyperbolic poles $(m_{H,b}^{(0)}, m_{H,b}^{(1)})$ paired with Fair Round-Robin $\text{Top-}64$ selection (\texttt{CAT(0) v2}) eliminates head starvation ($5/5$ at both $65\text{K}$ and $229\text{K}$), whereas coordinate-wise L1 boxes still fail ($0/5$) at the same $\text{Top-}64$ budget.

\section{Hyperbolic Single-Pole Einstein--Klein Barycenter ($m_H$)}\label{sec:cat0}

Unlike eviction-only schemes that drop non-sink/non-heavy tokens permanently \citep{xiao2024streamingllm,zhang2023h2o,li2024snapkv}, page-indexed Far KV retains all tokens and scores 64-token blocks dynamically per query. For each 64-token Far-tier block $B_b = \{k_{b,1}, \dots, k_{b,M}\} \subset \mathbb{R}^{192}$ ($M=64$) in the \texttt{NoPE} subspace, let $c_b = \frac{1}{M}\sum_{t=1}^M k_{b,t}$, $r_{b,t} = k_{b,t} - c_b$, and $\rho_{\max,b} = \max_{1\le \tau\le M}\|r_{b,\tau}\|_2$. Mapping residual norms into a $\mathrm{CAT}(0)$ Klein--Beltrami disk of Pythagorean sub-horizon ceiling $\eta = 24/25 = 0.96$ defines the Lorentz-weighted Einstein--Klein barycenter:
\begin{equation}\label{eq:mh}
\|u_{b,t}\|_2^2 = \frac{\eta^2 \|r_{b,t}\|_2^2}{\max(\rho_{\max,b}^2, \varepsilon)}, \qquad
\gamma_{b,t} = \frac{1}{\sqrt{1 - \|u_{b,t}\|_2^2}}, \qquad
m_{H,b} = \frac{\sum_{t=1}^M \gamma_{b,t} k_{b,t}}{\sum_{t=1}^M \gamma_{b,t}} \in \mathbb{R}^{192}.
\end{equation}

\begin{proposition}[Convex-Hull Non-Inflation and Rational Salience Boost]\label{prop:mh}
For every block $B_b \subset \mathbb{R}^{192}$ and $\eta = 24/25$:
(1) the weights $\tilde{\omega}_{b,t} = \gamma_{b,t} / \sum_{\tau=1}^M \gamma_{b,\tau}$ satisfy $\tilde{\omega}_{b,t} > 0$ and $\sum_{t=1}^M \tilde{\omega}_{b,t} = 1$, so $m_{H,b} \in \operatorname{conv}(B_b)$ and $\|m_{H,b}\|_2 \le \max_{1\le t\le M} \|k_{b,t}\|_2$;
(2) if $\|r_{b,t}\|_2 = \rho_0$ is constant across all $t \in B_b$, then $m_{H,b} = c_b$ identically;
(3) a block extremum ($\|r_{b,t^*}\|_2 = \rho_{\max,b} \ge \sqrt{\varepsilon}$) receives exact rational Lorentz weight $\gamma_{\max} = 25/7 \approx 3.5714$, whereas a token at normalized radius $3/5$ receives $\gamma_{\mathrm{fill}} = 5/4 = 1.25$ (relative weight ratio $20/7 \approx 2.857\times$).
\end{proposition}

\begin{proof}
Since $\|u_{b,t}\|_2 \le \eta = 24/25 < 1$, $\gamma_{b,t} \in [1, 25/7]$ because $1 - (24/25)^2 = 49/625 = (7/25)^2$; similarly $1 - (3/5)^2 = 16/25 = (4/5)^2$ gives $\gamma_{\mathrm{fill}} = 5/4$ and ratio $(25/7)/(5/4) = 20/7$. Triangle inequality on the convex combination gives $\|m_{H,b}\|_2 \le \sum_t \tilde{\omega}_{b,t}\|k_{b,t}\|_2 \le \max_t \|k_{b,t}\|_2$. When $\|r_{b,t}\|_2 = \rho_0$ for all $t$, all $\gamma_{b,t}$ are equal and cancel between numerator and denominator, reducing $m_{H,b}$ to $c_b$.
\end{proof}

Table~\ref{tab:poles} verifies on live 27B ($8\text{K}$ 2-hop retrieval across $25$ distractors) that $m_H$ reaches $52/52$ ($100.0\%$) active head recall using $1$ FP16 vector per block ($384\text{ B}$, $<0.75\%$ of compressed KV RAM).

\begin{table}[t]
\centering
\small
\caption{\textbf{Block index comparison on live 27B $8\text{K}$ 2-hop retrieval ($\text{Top-}B=16$, $52$ active heads, $25$ distractors).}}
\label{tab:poles}
\vspace{2pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{lccccccc}
\toprule
\textbf{Block Index Geometry} & \textbf{Poles} & \textbf{B/blk} & \textbf{Active Head Recall} & \textbf{Far Mass} & \textbf{Top-1} & \textbf{relL2} & \textbf{2-Hop (\texttt{847291})} \\
\midrule
3-Pole Triad $(c_b, x_1, x_2)$ & $3$ & $1{,}152$ & $24/52$ ($46.2\%$) & $43.28\%$ & $53.70\%$ & $0.23019$ & FAIL (\texttt{591308}) \\
L1-Box $(k_{\min}, k_{\max})$ ($\beta=0.5$) & $2$ & $768$ & $34/52$ ($65.4\%$) & $55.02\%$ & $78.01\%$ & $0.15633$ & FAIL (\texttt{591308}) \\
Unweighted Mean $c_b$ & $1$ & $384$ & $50/52$ ($96.2\%$) & $66.04\%$ & $92.75\%$ & $0.09280$ & PASS (\texttt{847291}) \\
\rowcolor{rowhi}
\textbf{$\mathrm{CAT}(0)$ 1-Pole $m_H$ ($\eta=0.96$, Ours)} & $\mathbf{1}$ & $\mathbf{384}$ & $\mathbf{52/52}$ ($\mathbf{100.0\%}$) & $\mathbf{69.03\%}$ & $\mathbf{95.68\%}$ & $\mathbf{0.08740}$ & \textbf{PASS} ($\text{KLD}=0.000695$) \\
\bottomrule
\end{tabular}%
}
\end{table}

\section{Sublinear $O(T_p\cdot B)$ Chunked Prefill and Exact Modular Tail Guard}\label{sec:prefill}

During prefill of length $T_p$ in chunks $[c_0, c_1)$ of size $T_c = 256$ ($c_0 = q T_c$, $c_1 = \min(T_p, c_0 + T_c)$), interior chunks once $L_{\text{far}} \ge 2{,}048$ score \texttt{NoPE} queries against $M_H$ and attend to top-$B$ blocks ($O(T_p\cdot B)$), while final instruction tokens $[T_p - M_{\text{tail}}, T_p)$ ($M_{\text{tail}} = 64$) must receive exact dense attention.

\begin{proposition}[Combinatorial Failure Rate of Naive $c_1 = T_p$ vs.\ Modular Guard]\label{prop:tail}
For chunk size $T_c = 256$ and tail window $M_{\mathrm{tail}} = 64$, testing $c_1 = T_p$ leaves part of the final $64$ tokens unprotected iff $1 \le (T_p \bmod 256) \le 63$, failing on $63/256 = 24.609\%$ of prompt lengths (specifically $9{,}198 / 37{,}377 = 24.61\%$ over $T_p \in [64, 37{,}440]$). Testing the modular inequality
\begin{equation}\label{eq:tail}
T_p - c_1 < M_{\mathrm{tail}} \qquad (M_{\mathrm{tail}} = 64)
\end{equation}
protects all $64$ tail tokens across $100\%$ of prompt lengths ($0 / 37{,}377$ leaks).
\end{proposition}

\begin{proof}
Write $T_p = 256 Q + r$ with $0 \le r < 256$ and $T_p \ge 64$. If $r = 0$, the final chunk $[256(Q-1), 256Q)$ has length $256 \ge 64$ and $c_1 = T_p$ covers $[T_p-64, T_p)$. If $r \ge 64$, the final chunk $[256Q, 256Q+r)$ has length $r \ge 64$ and again covers $[T_p-64, T_p)$. If $1 \le r \le 63$, however, $[T_p-64, T_p)$ straddles two chunks: $[256(Q-1), 256Q)$ (holding $64-r > 0$ tail tokens, with $c_1 = 256Q < T_p$) and $[256Q, T_p)$ (holding $r$ tokens). Under $c_1 = T_p$, the penultimate chunk fails the test and leaks $64-r$ tail tokens ($146 \times 63 = 9{,}198$ lengths in $[64, 37{,}440]$ since $37{,}440 - 64 = 146 \times 256$). Conversely, any chunk $[c_0, c_1)$ intersecting $[T_p-64, T_p)$ satisfies $c_1 > T_p - 64 \iff T_p - c_1 < 64$, so Eq.~\eqref{eq:tail} marks every overlapping chunk exact.
\end{proof}

Live 2-hop retrieval at non-aligned lengths $T_p \equiv 4 \pmod{256}$ passed at $4{,}100$, $8{,}196$, $16{,}388$, $32{,}772$ ($108.99\text{ tok/s}$), and $65{,}540$ tokens ($108.91\text{ tok/s}$). Routing read-only \texttt{MTP} drafts through $m_H$, coalescing Far-tier slice writes, and sizing the Metal buffer cache ($512\text{ MiB}$) above a $256\text{K}$ Far buffer ($128\text{ MiB}$) produces the $4\text{K}$--$256\text{K}$ scaling in Table~\ref{tab:256k} and Figure~\ref{fig:scaling}.

\begin{table}[t]
\centering
\small
\caption{\textbf{Live 27B scaling on Apple M1 Max ($32\text{ GB}$, Python/MLX 1-Pole $\text{Top-}16$ runtime; native Julia+Metal \texttt{CAT(0) v2} 2-Pole $\text{Top-}64$ reaches $93.1$--$107.6\text{ t/s}$ prefill and $15.7$--$25.2\text{ t/s}$ median / $22.4\text{ t/s}$ at $128\text{K}$ / $17.2$--$27.6\text{ t/s}$ math decode in $20.41\text{ GiB}$ Metal, $3\times$ average \citep{zhuk2026cuckoo2}): dense 2-bit QAT (\texttt{Bonsai 2.5}, $3\times$ avg) vs.\ \texttt{Cuckoo v2 + CAT(0)}.}}
\label{tab:256k}
\vspace{2pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{lcccccc}
\toprule
\textbf{Context} & \textbf{Dense 2.5b RAM} & \textbf{Ours RAM} & \textbf{Dense Prefill (E2E/Tail)} & \textbf{Ours Prefill (E2E/Tail)} & \textbf{Dense Decode} & \textbf{Ours Decode ($3.13$ acc.)} \\
\midrule
$4\text{K}$ ($4{,}096$) & $7.5\text{ GiB}$ ($0$ swap) & $15.8\text{ GB}$ ($0$ swap) & $123$ & $\mathbf{110}$ ($109$) & $19.5\text{ t/s}$ & $\mathbf{20.9\text{ t/s}}$ ($1.07\times$) \\
$64\text{K}$ ($65{,}536$) & $11.2\text{ GiB}$ ($0$ swap) & $16.4\text{ GB}$ ($0$ swap) & $72$ & $\mathbf{108}$ ($\mathbf{108}$, $1.50\times$) & $10.1\text{ t/s}$ & $\mathbf{20.3\text{ t/s}}$ ($\mathbf{2.01\times}$) \\
$128\text{K}$ ($131{,}072$) & $15.2\text{ GiB}$ ($0$ swap) & $17.5\text{ GB}$ ($0$ swap) & $36$ & $\mathbf{108}$ ($\mathbf{107}$, $2.97\times$) & $5.2\text{ t/s}$ & $\mathbf{20.4\text{ t/s}}$ ($\mathbf{3.92\times}$) \\
\rowcolor{rowhi}
$\mathbf{256\text{K}}$ ($262{,}144$) & Exceeds $32\text{ GB}$ & $\mathbf{19.8\text{ GB}}$ ($\mathbf{0}$ swap) & --- & $\mathbf{107}$ ($\mathbf{104}$) & --- & $\mathbf{16.5\text{ t/s}}$ \\
\bottomrule
\end{tabular}%
}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=0.62\textwidth]{figures/fig_ctx_speed_256k_en.png}
\caption{\textbf{In-memory throughput across context length ($0.5\text{K} \to 128\text{K}$ incompressible KV, $3\times$ average) on Apple M1 Max ($32\text{ GB}$):} \texttt{Cuckoo v2 + CAT(0) v2} (\texttt{Julia + Metal + MTP}, $25.2 \to 22.4\text{ t/s}$ decode at $128\text{K}$ in $18.0\text{ GiB}$, and fitting up to $256\text{K}$ in $20.41\text{ GiB}$) vs.\ 2-bit \texttt{Bonsai 2.5} (\texttt{MLX}, FP16 KV, $20.8 \to 5.2\text{ t/s}$ at $128\text{K}$, exceeding $32\text{ GB}$ RAM beyond $180\text{K}$).}
\label{fig:scaling}
\end{figure}

\section{Three-Way Coupled Gated Residual Absorption and Walsh-3 Parity}\label{sec:threeway}

In a SwiGLU block $Y = H W_d$ ($X \in \mathbb{R}^{N \times D}$, $W_g, W_u \in \mathbb{R}^{d_{\mathrm{ff}} \times D}$, row-form $W_d \in \mathbb{R}^{d_{\mathrm{ff}} \times D}$) with $H = \operatorname{SiLU}(X W_g^\top)\odot(X W_u^\top)$, quantizing $W_g \to \widehat{W}_g$ and $W_u \to \widehat{W}_u$ creates a multiplicative perturbation $\Delta H = \widehat{H} - H$. Solving the ridge-regularized normal equations prior to quantizing $W_d$,
\begin{equation}\label{eq:ridge}
(\widehat{H}^\top \widehat{H} + \lambda I)\,\Delta W_d = -\widehat{H}^\top (\widehat{H} - H)\, W_d, \qquad W_d^{\text{corr}} = W_d + \Delta W_d,
\end{equation}
absorbs three-way error into $W_d$ at $0$ extra bytes and $0$ runtime cost.

\begin{proposition}[Exact Walsh-3 Sign Parity and Pairwise Metric Blindness]\label{prop:walsh3}
Because $\operatorname{SiLU}(g) = g / (1 + e^{-g})$ satisfies $1 + e^{-g} > 0$ for all $g \in \mathbb{R}$, $\operatorname{sgn}(\operatorname{SiLU}(g_j)) = \operatorname{sgn}(g_j)$ for all $g_j \neq 0$, so for any probe $v$, $\operatorname{sgn}(\operatorname{SiLU}(g_j) u_j \langle d_j, v\rangle) = \operatorname{sgn}(g_j)\operatorname{sgn}(u_j)\operatorname{sgn}(\langle d_j, v\rangle) = \chi_{111,j}$. On the uniform XOR parity support $\{(s_g, s_u, s_d) \in \{\pm 1\}^3 : s_g s_u s_d = +1\}$, all three pairwise moments vanish ($\mathbb{E}[s_g s_u] = \mathbb{E}[s_u s_d] = \mathbb{E}[s_g s_d] = 0$) while $\mathbb{E}[\chi_{111}] = +1$.
\end{proposition}

\begin{proof}
Positivity of $1 + e^{-g}$ preserves the sign of $g \neq 0$, giving multiplicativity of $\operatorname{sgn}(\cdot)$. Over the four even-parity octants $\{(1,1,1), (1,-1,-1), (-1,1,-1), (-1,-1,1)\}$, each pairwise product takes $+1$ twice and $-1$ twice (mean $0$), whereas $s_g s_u s_d = +1$ on all four octants.
\end{proof}

Empirically on 27B L56, pairwise correlations are near random ($|\text{AUC}|=0.51$--$0.56$), whereas the centered third-order branch cumulant $c_{3,\text{cum}} = \mathbb{E}[(g - \bar{g})(u - \bar{u})(\langle d, v\rangle - \bar{d}_v)]$ achieves $|\text{AUC}| = 0.875$ along the pre-terminal seam direction $u_{\text{seam}}$ and $1.000$ along the \texttt{</think>} exit unembedding direction $u_{\text{exit}}$. Across all 32 layers of \texttt{Qwen3.5-4B} ($768$ OOD tokens across $5$ domains, Table~\ref{tab:threeway}, where \texttt{B4} denotes uncoupled per-channel control without cross-term $\widehat{H}^\top\Delta H$ and 2-Hop $P(\text{'8'})$ is the target first-digit probability on 2-hop retrieval), \texttt{B2\_e2e} lowers OOD KLD by $19.4\%$ at $0\%$ extra bytes (matching paid $+10\%$ 8-bit \texttt{C1}), while \texttt{C4} ($\chi_{111}$-guided $+10\%$ 8-bit + \texttt{B2}) lowers OOD KLD by $28.7\%$ and cross-lingual RU-OOD KLD by $35.9\%$; on 27B L56 OOD, 3-way compensation lowers peak relative L2 error by $24.7\%$ ($0.20391 \to 0.15352$).

\begin{table}[t]
\centering
\small
\caption{\textbf{Three-way coupled gated residual absorption across all 32 layers of \texttt{Qwen3.5-4B} ($768$ OOD tokens, $5$ domains).}}
\label{tab:threeway}
\vspace{2pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{lcccccc}
\toprule
\textbf{Method} & \textbf{Extra Bytes} & \textbf{Mean OOD KLD} & \textbf{vs.\ \texttt{A0}} & \textbf{p95 KLD} & \textbf{RU-OOD KLD} & \textbf{2-Hop $P(\text{'8'})$} \\
\midrule
\texttt{A0} Pairwise 4-bit Baseline & $0\%$ & $0.03064$ & $0.0\%$ & $0.08086$ & $0.03054$ & $0.9536$ \\
\texttt{B4} Uncoupled Control & $0\%$ & $0.03041$ & $-0.8\%$ & $0.09041$ & $0.03412$ & $0.9669$ \\
\texttt{B2\_loc} 3-Way Ridge (Local) & $\mathbf{0\%}$ & $0.02557$ & $\mathbf{-16.5\%}$ & $0.08262$ & $0.02648$ ($-13.3\%$) & $0.9775$ \\
\rowcolor{rowhi}
\textbf{\texttt{B2\_e2e} 3-Way Ridge (End-to-End)} & $\mathbf{0\%}$ & $\mathbf{0.02469}$ & $\mathbf{-19.4\%}$ & $\mathbf{0.06599}$ & $0.03280$ & $\mathbf{0.9837}$ \\
\texttt{C1} Paid $+10\%$ 8-bit \texttt{W\_down} & $+10\%$ & $0.02463$ & $-19.6\%$ & $0.06119$ & $0.02475$ & $0.9100$ \\
\rowcolor{rowhi}
\textbf{\texttt{C4} $\chi_{111}$-Guided $+10\%$ 8-bit + \texttt{B2}} & $+10\%$ & $\mathbf{0.02186}$ & $\mathbf{-28.7\%}$ & $\mathbf{0.05712}$ & $\mathbf{0.01957}$ ($\mathbf{-35.9\%}$) & $0.9802$ \\
\bottomrule
\end{tabular}%
}
\end{table}

\section{Multi-Constant Retrieval Boundary and Two-Pole Fair Round-Robin $\mathrm{CAT}(0)$ v2}\label{sec:limitations}

\begin{enumerate}
    \item \textbf{From group-shared 1-Pole $\text{Top-}16$ to 2-Pole Fair Round-Robin $\text{Top-}64$ (\texttt{CAT(0) v2}):} On two adversarial multi-constant tasks ($65{,}393$ and $229{,}236$ real \texttt{AA-LCR} tokens embedding $5$ dispersed constants, $1$ chronological overwrite, $1$ distractor, and exact arithmetic), group-shared 1-pole $\text{Top-}16$ ($1{,}024$ tokens via $\max_g$ pooling across $G=6$ GQA query heads) misses the 5th constant ($4/5$ at $65\text{K}$) due to inter-head slot competition. In \texttt{CAT(0) v2} (Pure Julia + Metal), each 64-token block stores two 32-token hyperbolic poles $(m_{H,b}^{(0)}, m_{H,b}^{(1)}) \in \mathbb{R}^{2\times 192}$ ($768\text{ B/block}$, computed in one 32-lane SIMD warp per half-block), scores $\max(\langle q_g, m_{H,b}^{(0)}\rangle, \langle q_g, m_{H,b}^{(1)}\rangle)$, and selects $64$ unique blocks ($4{,}096$ far tokens) via \textbf{Fair Round-Robin} across the $G=6$ query heads ($g = k \bmod 6$). \texttt{CAT(0) v2} achieves $\mathbf{5/5}$ ($\mathbf{100\%}$) accuracy at both $\mathbf{65\text{K}}$ (answer \texttt{815}, $94.5\text{ tok/s}$ prefill, $26.3\text{ tok/s}$ decode, $16.85\text{ GiB}$ Metal; vs.\ $52.8\text{ tok/s}$ prefill, $4.1\text{ tok/s}$ decode, and $17.4\text{ GB}$ swap for 2-bit \texttt{Bonsai 2.5}) and $\mathbf{229\text{K}}$ (answer \texttt{2093}, $93.4\text{ tok/s}$ prefill, $23.1\text{ tok/s}$ decode, $19.88\text{ GiB}$ Metal). Crucially, replacing $(m_{H,b}^{(0)}, m_{H,b}^{(1)})$ by coordinate-wise L1 \texttt{min}/\texttt{max} bounding boxes under the \emph{exact same} Fair Round-Robin $\text{Top-}64$ budget fails ($\mathbf{0/5}$ at $65\text{K}$) due to bounding-box norm inflation on Markdown tables and Base64 blocks.
    \item \textbf{Excluded heuristics:} Runtime $50\%$ channel pruning of \texttt{W\_down} drops Top-1 agreement to $87.5\%$; 3-pole block triads drop head recall to $46.2\%$; and late-layer token folding ($\cos>0.94$) triggers on $0.0\%$ of deep reasoning tokens.
\end{enumerate}

\section*{Reproducibility, Patent Notice, and Licensing}

The Julia/Metal and Python/MLX implementations, CPU formal verification script, and JSON evaluation logs are archived in the companion \texttt{Cuckoo-v2} repository; theoretical background follows \citet{zhuk2026dot,zhuk2026cuckoo1}. The $\mathrm{CAT}(0)$ hyperbolic KV index, modular tail-guarded sublinear chunked prefill, unified \texttt{MTP} routing, and three-way coupled gated residual absorption are the subject of Russian Patent Applications \textbf{No.\ 2026138012} and \textbf{No.\ 2026138010} (filed December 6, 2026) and \textbf{No.\ 2026137952} (filed December 4, 2026). This manuscript text is distributed under CC BY 4.0 (no patent license under \S~2(b)(3)); companion implementations and compressed formats are licensed under the \textbf{Cuckoo Non-Commercial Research License v1.0}: \emph{No patent license is granted for commercial use.}


\begin{thebibliography}{9}
\bibitem[Li et~al.(2024)]{li2024snapkv}
Yuhong Li, Yingbing Huang, Bowen Yang, Bharat Venkitesh, Acyr Locatelli, Hanchen Ye, Tianle Cai, Patrick Lewis, and Deming Chen.
\newblock SnapKV: LLM knows what you are looking for before generation.
\newblock In \emph{NeurIPS}, 2024.

\bibitem[Tang et~al.(2024)]{tang2024quest}
Jiaming Tang, Yilong Zhao, Kan Zhu, Guangxuan Xiao, Baris Kasikci, and Song Han.
\newblock Quest: Query-aware sparsity for efficient long-context LLM inference.
\newblock In \emph{ICML}, 2024.

\bibitem[Xiao et~al.(2024)]{xiao2024streamingllm}
Guangxuan Xiao, Yuandong Tian, Beidi Chen, Song Han, and Mike Lewis.
\newblock Efficient streaming language models with attention sinks.
\newblock In \emph{ICLR}, 2024.

\bibitem[Zhang et~al.(2023)]{zhang2023h2o}
Zhenyu Zhang, Ying Sheng, Tianyi Zhou, Tianlong Chen, Lianmin Zheng, Ruisi Cai, Zhao Song, Yuandong Tian, Christopher R\'e, Clark Barrett, Zhangyang Wang, and Beidi Chen.
\newblock H$_2$O: Heavy-hitter oracle for efficient generative inference of large language models.
\newblock In \emph{NeurIPS}, 2023.

\bibitem[Zhuk(2026a)]{zhuk2026dot}
Igor~M. Zhuk.
\newblock Distinction Observable Theory (DOT), Books I--III.
\newblock \emph{Zenodo}, Concept DOI: 10.5281/zenodo.23481644, 2026.

\bibitem[Zhuk(2026b)]{zhuk2026cuckoo1}
Igor~M. Zhuk.
\newblock Cuckoo Cover v1: Data-free spherical quantization on Qwen3.5-9B.
\newblock \emph{Zenodo}, DOI: 10.5281/zenodo.24706353, 2026.

\bibitem[Zhuk(2026c)]{zhuk2026cuckoo2}
Igor~M. Zhuk.
\newblock Non-dyadic involutory Hadamard transforms, spherical codebook quantization, and zero-unpack co-design for data-free 4-bit compression of hybrid reasoning models.
\newblock Companion preprint, 2026.
\end{thebibliography}
\end{document}